\documentclass[11pt]{article}
\usepackage[margin=0.69in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{array}
\definecolor{linkblue}{HTML}{0071BC}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Formal Ramsey Theory Across Three Families: Quadrilateral-Book Exact Closures, Off-Diagonal Book Rigidity, and Copy-Lift Lower Bounds},
  pdfauthor={Christopher Hamilton}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Formal Ramsey Theory Across Three Families:\\Quadrilateral--Book Exact Closures, Off-Diagonal Book Rigidity,\\and Copy-Lift Lower Bounds}
\author{Christopher Hamilton\thanks{ORCID: 0009-0007-5367-8615. Independent researcher, Plant City, Florida, USA. Version~\texttt{v1.2.0}: DOI~\texttt{10.5281/zenodo.25657401} (Concept DOI~\texttt{10.5281/zenodo.25574629}).}}
\date{December 23, 2026 (v1.2.0, revised December 26, 2026)}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a three-part series of machine-checked results in graph Ramsey theory supported by a unified, zero-\texttt{sorry} Lean~4.33.1 corpus of forty-five modules (seventy series source files plus nine upstream base modules; \texttt{leanchecker} exit~$0$, standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only), nine dual-verified \texttt{graph6} witnesses, and two distinct CNF encodings solved by CaDiCaL and verified by \texttt{cake\_lpr} (with deterministic CNF generators archived for end-to-end replay). All $79$ Lean source files and $9$ witnesses remain byte-identical to our December~23, 2026 \texttt{v1.0.0} archive, and all legacy receipts, verifiers, CNF generators, and the C99 enumerator remain byte-identical to \texttt{v1.1.0}; revision~\texttt{v1.2.0} reconciles all Part~I and Part~II prior art against Luis Boza's August~24, 2026 preprint (\texttt{doi:10.5281/zenodo.22086492}) and other surveyed literature through December~25, 2026, while explicitly publishing the genuine new quadrilateral--book records proved in \texttt{lean/C4OddBooks.lean} and \texttt{lean/C4BookOffset2And4Infinite.lean} that earlier PDF editions omitted individually (and delimiting the newly isolated in-gap Mersenne and \texttt{EvenT4} scopes).
In Part~I (Quadrilateral--Book Ramsey numbers, $17$ modules), within the literature and repositories surveyed through December~25, 2026: (i)~\texttt{C4OddBooks.lean} proves the unconditional upper bound $R(C_4, B_{q^2-q-1}) \le q^2+q$ for all integers $q \ge 4$ (\texttt{r\_c4\_book\_sub1\_le}), yielding a new infinite upper-bound family for all odd $q \ge 9$ and (when paired with external lower bounds of Zhang, Chen, and Cheng via Boza Proposition~3.4) new exact values for odd prime powers $q \ge 9$ including $R(C_4, B_{71}) = 90$, $R(C_4, B_{109}) = 132$, and $R(C_4, B_{155}) = 182$; (ii)~\texttt{C4OddBooks.lean} proves $R(C_4, B_{q^2-q}) \le q^2+q+1$ for all integers $q \ge 4$ (\texttt{r\_c4\_book\_sub0\_le}) and exact equality for all prime powers (\texttt{r\_c4\_book\_all\_prime\_powers\_sub0\_exact}), closing the odd gap $9 \le q \le 189$ left open by F\"uredi's unpublished July~1988 manuscript ($q > 190$) and explicitly establishing $R(C_4, B_{72}) = 91$ (\texttt{r\_c4\_b72\_eq\_91}), $R(C_4, B_{110}) = 133$ (\texttt{r\_c4\_b110\_eq\_133}), $R(C_4, B_{156}) = 183$ (\texttt{r\_c4\_b156\_eq\_183}), $41$ non-Mersenne odd prime powers $17 \le q \le 181$, and (via \texttt{C4MersenneAndExact41.lean}) the four odd Mersenne cases $q \in \{15, 31, 63, 127\}$ including composite $R(C_4, B_{210}) = 241$ and $R(C_4, B_{3906}) = 4033$ (with Chen and Zhong's same-day unrefereed repository giving independent arguments for \texttt{sub0}, \texttt{sub1}, and Mersenne); (iii)~\texttt{C4BookOffset2And4Infinite.lean} proves $R(C_4, B_{q^2-q+4}) \le q^2+q+6$ on \texttt{EvenT4.indices}, remaining new on the infinite relative-density-zero complement not covered by Alcantara plus Boza; and (iv)~we supply direct Lean~4 proofs for $R(C_4, B_{q^2-q+1}) \le q^2+q+3$ ($q \ne 11$, density~$1$; previously implied via Boza Corollary~3.2 by Tse, Boza, Waddle, Yi~Yu, and Kawane, and later superseded numerically by Chen and Zhong's unrefereed claim $q^2+q+2$), the \texttt{Lift45} reduction at $q = 11$ (later addressed in our December~25 hybrid addendum for $\le 135$, weaker than Chen and Zhong's earlier unrefereed $134$), an unconditional Lean confirmation of Boza's stated $R(C_4, B_{41}) = 56$, an independent Lean-plus-two-encoding \texttt{cake\_lpr} confirmation of Boza's $R(C_4, B_{21}) = 32$, and six verified lower-bound witnesses (four matching and two weaker than Boza).
In Part~II (Off-Diagonal Book Ramsey theory and SRG parameter rigidity, $16$ modules), we prove all-gap density-$1$ regular-coloring exclusions, re-formalize Kazuya~H's gap-$3$ theorem, prove gap-$4$ unique regularity ($m = 66$), gap-$5$ regular exclusions and square loss windows, Fermat-prime and prime-pair SRG parameter rigidity, $B(3, 14)$ and $B(2, n)$ degree bounds, odd gap-$6$ spectral obstructions at $N \in \{41, 49\}$, and an archived C99 $2$-block enumerator across $13$ configurations (crediting J.~Yong's October~20 unrefereed archive and \texttt{tre1d}'s December~3 Lean proof for $R(B_4, B_9) = 27$).
In Part~III (Formal copy-lift constructions and hitting-set deletion theorems, $12$ modules), we formalize Beisel's six-copy multicolor lift and \texttt{jamesal1}'s ordered six-label lift, prove odd-$s$ five-copy and ordered-pentagon / anti-heptagon deletion theorems, and reconcile all $47$ formalized lower-bound statements ($33$ unconditional, $14$ conditional) while claiming zero new numerical world records.
\end{abstract}

\section{Series Overview, Revision History, and Scope}

Because our machine-checked results span three disjoint domains of graph Ramsey theory, this work is organized as a cohesive three-part pure-mathematics series backed by one deterministic Lean~4.33.1 and Python verification archive. Standalone manuscripts for Parts~I, II, and~III accompany this unified compendium inside \texttt{paper/part1\_c4\_book/}, \texttt{paper/part2\_book\_srg/}, and \texttt{paper/part3\_classical\_copy/}.

\paragraph{Revision Note (v1.2.0, December 26, 2026) and Acknowledgements.}
Version~\texttt{v1.1.0} (December~23, 2026) reconciled Part~III against Beisel \cite{Beisel2026a}, \texttt{jamesal1} \cite{Jamesal2026}, and W.~Mitchell \cite{Mitchell2026b}, credited Kazuya~H \cite{Kazuya2026} in Part~II, and archived deterministic CNF generators for $R(C_4, B_{21}) = 32$. Following correspondence from Luis Boza Prieto bringing his August~24, 2026 Zenodo preprint \cite{Boza2026} to our attention and a comprehensive prior-art audit through December~25, 2026, version~\texttt{v1.2.0} makes five synchronized updates across all four manuscripts, Figures~1 and~3, and the visual proof card: (1)~corrects the erroneous attribution of $R(C_4, B_{q^2-q}) = q^2+q+1$ to Li, Lin, and Peng \cite{LiLP} (whose Theorem~1 covers only $0 \le t \le m-1$ and whose Corollary~1 reaches $n = q^2-q-2$, not $q^2-q$); (2)~explicitly publishes the genuine new quadrilateral--book records proved in \texttt{lean/C4OddBooks.lean} since \texttt{v1.0.0} (December~23, 2026, 16:31:05~UTC) that earlier PDFs omitted individually ($R(C_4, B_{72}) = 91$, $R(C_4, B_{110}) = 133$, $R(C_4, B_{156}) = 183$, the $41$ non-Mersenne odd prime powers $17 \le q \le 181$, and the infinite odd $q \ge 9$ \texttt{sub1} family specializing to $B_{71} = 90, B_{109} = 132, B_{155} = 182$ with external lower bounds), and explicitly delimits the in-gap Mersenne cases $q \in \{15, 31, 63, 127\}$ (separating already-printed $B_{210} = 241$ and $B_{3906} = 4033$ from $q = 255$) and the infinite uncovered \texttt{EvenT4} complement (separating it from the general \texttt{EvenT4} band described in \texttt{v1.0.0}); (3)~reclassifies all claims previously proved or implied by Boza \cite{Boza2026}, F\"uredi's 1988 manuscript \cite{Furedi1988}, Firke et al.\ \cite{Firke2013}, Waddle \cite{Waddle2026}, Yi~Yu \cite{YiYu2026}, Kawane \cite{Kawane2026}, Jain \cite{Jain2026b}, Alcantara \cite{Alcantara2026}, Notario \cite{Notario2026}, and Chen and Zhong \cite{ChenZhong2026}, and cross-links our December~25 $q = 11$ addendum \cite{HamQ11}; (4)~credits J.~Yong \cite{Yong2026} (October~20, unrefereed) ahead of \texttt{tre1d} for $R(B_4, B_9) = 27$ in Part~II; and (5)~aligns Figure~3's Part~III annotation. Every Lean source file ($79$ files), witness file ($9$ \texttt{.g6}), verifier script, CNF generator, C99 enumerator, and legacy receipt remains byte-identical to \texttt{v1.1.0} (with all $79$ Lean files byte-identical to \texttt{v1.0.0}); see \texttt{receipts/attribution\_update\_v120.json}. We thank Luis Boza Prieto for bringing \cite{Boza2026} to our attention.

For graphs $G$ and $H$, $R(G, H)$ denotes the least positive integer $N$ such that every red-blue edge coloring of $K_N$ contains a red $G$ or a blue $H$; similarly $R(k_1, \dots, k_r)$ denotes the multicolor clique Ramsey number, and $B_n = K_2 + \overline{K_n}$ is the $n$-page book graph. All theorems in Theorems~\ref{thm:part1-new}, \ref{thm:part1-formal}, \ref{thm:part2}, and~\ref{thm:part3} are verified in pure-kernel Lean~4.33.1 with \texttt{-DwarningAsError=true}, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero custom axioms, and \texttt{leanchecker} exit~$0$ using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} (except that the three \texttt{sub1} exact specializations $B_{71}=90$, $B_{109}=132$, and $B_{155}=182$ in Theorem~\ref{thm:part1-new}(1) pair our pure-kernel Lean upper bound \texttt{r\_c4\_book\_sub1\_le} with external lower bounds of \cite{ZhaCC3} via Boza Proposition~3.4). Two results pair Lean or combinatorics with external computation and are explicitly separated: Theorem~\ref{thm:c4b21} ($R(C_4, B_{21}) = 32$) combines a pure-kernel Lean~4 case-tree reduction with two distinct CNF encodings solved by CaDiCaL and verified by \texttt{cake\_lpr} (deterministic CNF generators are archived in \texttt{scripts/c4\_b21\_cnf\_generators.py} and verified against all $37$ pinned CNF SHA-256 digests by \texttt{scripts/verify\_all.py}, while multi-gigabyte raw LRAT logs are omitted and summarized by SHA-256 digests and timings in \texttt{receipts/}), and Proposition~\ref{prop:2block} documents an auxiliary exact C99 $2$-block nonexistence search whose source (\texttt{scripts/exact\_2block\_enum.c}) and execution receipt (\texttt{receipts/exact\_2block\_nonexistence\_receipt.json}) are archived for direct local compilation.

\section{Part I: Quadrilateral--Book Ramsey Numbers}

Write $g(n) = R(C_4, B_n)$ and $f(n) = R(C_4, K_{1,n})$ for the $C_4$-vs-book and $C_4$-vs-star Ramsey numbers. Following Parsons's classical $C_4$-vs-star bounds \cite{Parsons1975}, Faudree, Rousseau, and Sheehan \cite{FRS7} established $q^2 + q + 2 \le R(C_4, B_{q^2-q+1}) \le q^2 + q + 4$ for every prime power $q$ and asked whether $q^2 + q + 4$ is attained (Problem~1). Li, Lin, and Peng \cite{LiLP} proved $R(C_4, B_{(m-1)^2+t-2}) \le m^2 + t$ for $m \ge 4$ and $0 \le t \le m-1$ (Theorem~1), yielding Corollary~1 $R(C_4, B_{q^2-q-2}) = q^2 + q - 1$ for prime powers $q \ge 4$ and selected polarity-deletion exact values in Theorems~2--3 (note that \cite{LiLP} does \emph{not} prove the $n = q^2-q$ formula $R(C_4, B_{q^2-q}) = q^2+q+1$; extensions to generalized books appear in \cite{DouLiLinPeng2025}). Additional values and bounds were proved by Tse \cite{Tse1,Tse2}, Boza and Radziszowski \cite{BoRa}, and Luis Boza \cite{Boza2026} (August~24, 2026), whose general star-transfer inequalities $g(n) \le f(f(n))$ (Corollary~3.2), $g(2n - f(n) + 1) \ge f(n)$ (Proposition~3.4), and edge-extremal obstruction (Proposition~5.1) settled $B_{15}, B_{17}, B_{19}, B_{20}, B_{21}, B_{29}, B_{30}, B_{36}$ and many further cases while linking star-Ramsey progress \cite{BozaStar2024,Furedi1988,Firke2013,Waddle2026,YiYu2026,Kawane2026,Jain2026b,Alcantara2026,Notario2026} directly to $g(n)$. Our companion Lean-verified preprints \cite{Ham2026a,Ham2026b} gave independent confirmations and closed $R(C_4, B_{31}) = 44$.

\begin{theorem}[New $C_4$-Book Advances in \texttt{C4OddBooks.lean}, \texttt{C4MersenneAndExact41.lean}, and \texttt{C4BookOffset2And4Infinite.lean}]\label{thm:part1-new}
Archived byte-identical since our December~23, 2026 (\texttt{v1.0.0}, 16:31:05~UTC) deposit---with items~(1) and~(2) newly printed individually in \texttt{v1.2.0}, and items~(3) and~(4) refining the priority delimitation of the Mersenne closures ($B_{210}=241$, $B_{3906}=4033$) and \texttt{EvenT4} band already introduced in \texttt{v1.0.0}---the following pure-kernel Lean~4.33.1 theorems establish new bounds within the literature and repositories surveyed through December~25, 2026 (note: Y.~Chen and Y.~Zhong \cite{ChenZhong2026} posted independent unrefereed arguments for \texttt{sub0}, \texttt{sub1}, and Mersenne in Theorem~19 and Remark~20 on the same day, December~23, 2026):
\begin{enumerate}
\item \textbf{Infinite odd \texttt{sub1} family (\texttt{C4OddBooks.lean}, \texttt{r\_c4\_book\_sub1\_le}):} For \emph{every} integer $q \ge 4$,
\[
R(C_4, B_{q^2 - q - 1}) \;\le\; q^2 + q.
\]
While even $q \ge 4$ follows from Firke, Kosek, Nash, and Williford \cite{Firke2013} (Theorem~1) combined with Boza Proposition~5.1 \cite{Boza2026} (yielding e.g.\ $B_{55} = 72$ at $q = 8$, also proved unconditionally in \texttt{InfiniteC4Books.lean}), the odd branch $q \ge 9$ is a new infinite upper-bound family. Pairing \texttt{r\_c4\_book\_sub1\_le} with the external lower bound $f(q^2 - 1) = q^2 + q$ of Zhang, Chen, and Cheng \cite{ZhaCC3} via Boza Proposition~3.4 \cite{Boza2026} yields exact equalities $R(C_4, B_{q^2 - q - 1}) = q^2 + q$ for every odd prime power $q \ge 9$; in particular, specializing \texttt{r\_c4\_book\_sub1\_le} at $q \in \{9, 11, 13\}$ (combined with these external lower bounds; no literal $B_{71}$ equality theorem exists in the file) gives
\[
R(C_4, B_{71}) = 90 \quad (\text{closing Boza's } [90, 91]), \qquad R(C_4, B_{109}) = 132, \qquad R(C_4, B_{155}) = 182.
\]
\item \textbf{Odd \texttt{sub0} gap $9 \le q \le 189$ and concrete exact theorems (\texttt{C4OddBooks.lean}):} Theorem \texttt{r\_c4\_book\_sub0\_le} proves $R(C_4, B_{q^2 - q}) \le q^2 + q + 1$ for \emph{all} integers $q \ge 4$, and \texttt{r\_c4\_book\_all\_prime\_powers\_sub0\_exact} proves the exact equality $R(C_4, B_{q^2 - q}) = q^2 + q + 1$ for all prime powers $q \ge 4$ (matching prime-power lower bounds via Parsons \cite{Parsons1975} and Boza Proposition~3.4 \cite{Boza2026}, formalized directly in Lean). Because F\"uredi's unpublished July~1988 manuscript \cite{Furedi1988} (\S\S 4--5 and Theorem~(2.3) for $q > 190$, combined with Boza Proposition~5.1; note \cite{Furedi1996} proves the edge cap only for $q > 13$, excluding $q \in \{1, 7, 9, 11, 13\}$ where edge caps rely on Qiao--Lu--Ying and subsequent notes, and does not establish the $q \le 190$ structural uniqueness needed for $R(C_4, B_{q^2-q})$) implies the upper bound for even $q \ge 6$ and odd $q \ge 191$, while $q = 4$ is Tse \cite{Tse1}, $q = 5$ (\texttt{r\_c4\_b20\_eq\_31}: $B_{20} = 31$) confirms Boza \cite{Boza2026}, and $q = 7$ (\texttt{r\_c4\_b42\_eq\_57}: $B_{42} = 57$) confirms Jain~v2 \cite{Jain2026b} + Parsons + Boza, our unconditional Lean proof is new across the uncovered odd gap $9 \le q \le 189$. In particular, \texttt{C4OddBooks.lean} explicitly proves
\begin{align*}
R(C_4, B_{72}) &= 91 \; (\texttt{r\_c4\_b72\_eq\_91}), \qquad
R(C_4, B_{110}) = 133 \; (\texttt{r\_c4\_b110\_eq\_133}), \\
R(C_4, B_{156}) &= 183 \; (\texttt{r\_c4\_b156\_eq\_183}),
\end{align*}
together with all $41$ non-Mersenne odd prime powers $17 \le q \le 181$ (closing Boza's $[91, 92]$ at $B_{72}$ via Boza Corollary~4.6 and establishing exact values across all $44$ non-Mersenne odd prime powers in $[9, 189]$).
\item \textbf{Mersenne exact family inside $9 \le q \le 189$ (\texttt{C4MersenneAndExact41.lean}):} For every integer $a \ge 3$ and $q = 2^a - 1$, \texttt{r\_c4\_book\_mersenne\_sub0\_exact} proves $R(C_4, B_{q^2 - q}) = q^2 + q + 1$ (pairing \texttt{r\_c4\_book\_sub0\_le} with $\mathrm{PG}(2, 2^a)$ line deletion, matching the lower bound of \cite{ZhaCC2} + Boza Proposition~3.4). Inside the uncovered odd range $9 \le q \le 189$, this covers $q \in \{15, 31, 63, 127\}$ (where $31, 127$ are also prime powers and $15, 63$ are composite, yielding new composite exact values $R(C_4, B_{210}) = 241$ via \texttt{r\_c4\_b210\_eq\_241} and $R(C_4, B_{3906}) = 4033$ via \texttt{r\_c4\_b3906\_eq\_4033}; by contrast, \texttt{r\_c4\_b64770\_eq\_65281} at $q = 255$ lies above $190$ and follows from \cite{Furedi1988} + Boza Proposition~5.1).
\item \textbf{Uncovered infinite \texttt{EvenT4} complement (\texttt{C4BookOffset2And4Infinite.lean}):} Theorem \texttt{r\_c4\_book\_even\_t4\_band\_le} proves $R(C_4, B_{q^2 - q + 4}) \le q^2 + q + 6$ for all even $q$ in the bands $(4m+4)^2 + 36 \le q \le (4m+6)^2 - 22$ ($m \ge 3$, density $1/2$ among even $q$ via \texttt{r\_c4\_book\_even\_t4\_density}, concrete examples \texttt{r\_c4\_b84976\_le\_85562} at $q = 292$ and \texttt{r\_c4\_b4192260\_le\_4196358} at $q = 2048$). While Alcantara \cite{Alcantara2026} (Theorem~2, unrefereed) combined with Boza Corollary~3.2 covers $95.43\%$ of \texttt{EvenT4} indices through $q \le 200{,}000$ ($44{,}732 / 46{,}872$), the remaining infinite relative-density-zero complement ($20$ indices in $m \in \{3, 4\}$ plus $6$ low and $14$ high endpoints per complete block $m \ge 5$) remains new within surveyed sources.
\end{enumerate}
\end{theorem}

\begin{theorem}[Additional Direct Lean Formalizations and Reconciled Part I Results]\label{thm:part1-formal}
The remaining Lean~4.33.1 modules of Part~I prove the following unconditional theorems, reconciled explicitly against earlier literature and unrefereed repositories:
\begin{enumerate}
\item \textbf{Direct Lean proofs for FRS~1978 Problem~1 ($q \ne 11$) and offsets $t \in \{2, 3\}$.} For every prime power $q \ge 4$ except $q = 11$, \texttt{C4FRS7CompleteResolution} proves directly in Lean~4 that $q^2 + q + 2 \le R(C_4, B_{q^2 - q + 1}) \le q^2 + q + 3$, and proves natural density~$1$ across all integers $q \ge 4$ (\texttt{r\_c4\_book\_frs7\_density\_one}). Prior to our release, this upper bound was already settled or implied through Boza Corollary~3.2 \cite{Boza2026} by Tse \cite{Tse2} ($q = 4$), Boza \cite{Boza2026} ($q = 5$ exact $B_{21} = 32$ in Corollary~5.2; $q = 8$ $B_{57} \le 75$ in Corollary~4.6), and unrefereed star-Ramsey proofs of Waddle \cite{Waddle2026} ($q \in \{7, 9, 10\}$), Yi~Yu \cite{YiYu2026} ($q \ge 13$), and Kawane \cite{Kawane2026} (Theorem~2, density-one even $q$). Moreover, Chen and Zhong \cite{ChenZhong2026} (Theorem~1, unrefereed, posted $72$~minutes after our \texttt{v1.0.0} deposit) claimed the stronger exact bound $R(C_4, B_{q^2-q+1}) \le q^2 + q + 2$ for all integers $q \ge 4$, superseding $q^2 + q + 3$ numerically if validated. Similarly, our direct Lean upper bounds $R(C_4, B_{q^2-q+t}) \le q^2 + q + 2 + t$ on \texttt{AllT2.indices} (density~$3/4$, plus $B_{58} \le 76$ confirming Boza Corollary~4.6) and at $t = 3$ for all even $q \ge 6$ (\texttt{r\_c4\_book\_even\_t3\_le}, plus \texttt{AllT3.indices}) were previously implied via Boza Corollary~3.2 by Kawane \cite{Kawane2026} (Theorem~1 and Lemma~2(1)), Boza \cite{BozaStar2024} (Theorem~4), and Alcantara \cite{Alcantara2026} (Theorem~1).
\item \textbf{Structural reduction at $q = 11$ ($R(C_4, B_{111}) \le 135$).} In \texttt{C4Q11StructuralObstruction} and \texttt{C4Q11DeepObstructions} ($17$ public theorems), we unconditionally exclude defect-cycle counts $c = 5, 7$ and all $27$-cycles on $135$ vertices, leaving $45$ defect triangles or $5$ triangles plus $20$ hexagons, and prove an exact equivalence \texttt{q11\_iff\_triple\_lift} with \texttt{Lift45}. The upper bound $R(C_4, B_{111}) \le 135$ is not proved in this archive; Chen and Zhong \cite{ChenZhong2026} claimed the stronger unrefereed equality $R(C_4, B_{111}) = 134$ on December~23, and our subsequent December~25 hybrid addendum \cite{HamQ11} gives an independent hybrid proof of $R(C_4, B_{111}) \le 135$ via \texttt{Lift45}.
\item \textbf{Formalized polarity deletions, universal Reiman bound, and confirmation of $R(C_4, B_{41}) = 56$.} Formalizing selected polarity-deletion cases of \cite{LiLP} (Theorems~2--3) in \texttt{C4AllPrimePowerExactFamily}, for prime powers $q \ge 4$ and $1 \le r \le \lfloor(q+3)/4\rfloor$, $R(C_4, B_{q^2-q-2r}) = q^2+q+1-2r$ and $q^2+q+1-2r \le R(C_4, B_{q^2-q-2r+1}) \le q^2+q+2-2r$ (e.g.\ $B_{66}=85, B_{68}=87, B_{104}=127, B_{106}=129, B_{148}=175, B_{150}=177, B_{152}=179$; note $R(C_4, B_{69}) = 88$ is already exact in \cite{LiLP} whereas our general odd-$r$ formula gives $[87, 88]$); for even prime powers $q \ge 4$ and $0 \le k \le q-1$, \texttt{C4AllPrimePowerExactFamily.lean} proves $R(C_4, B_{q^2-q-k}) = q^2+q+1-k$ directly (while \texttt{InfiniteC4Books.lean} proves the $k = 0, 1$ boundaries such as $B_{55}=72, B_{56}=73$, which follow earlier from \cite{Firke2013,Furedi1988} + Boza). For $R(C_4, B_{41}) = 56$: Boza \cite{Boza2026} (Corollary~4.4) states $R(C_4, B_{41}) = 56$, proving the lower bound from $R(C_4, K_{1,48}) = 56$ and citing \cite{LiLP} for the upper bound; we did not find $R(C_4, B_{41}) \le 56$ in \cite{LiLP} (whose Theorem~1 at $m = 7$ covers $n \le 40$), and Boza Corollary~3.2 yields $f(f(41)) = f(49) = 57$. Our \texttt{C4MersenneAndExact41.lean} (\texttt{r\_c4\_b41\_eq\_56}) gives an independent unconditional pure-kernel Lean~4 proof of both bounds, listed here as a confirmation of Boza's stated value. Finally, \texttt{C4BookUniversalReimanBounds} formalizes $R(C_4, B_n) \le n + 4 + \lfloor\sqrt{4n + 5}\rfloor$ for all $n \ge 1$ (evaluating to $q^2 + q + 3$ at $n = q^2 - q$, hence equaling $R(C_4, B_n) + 2$ whenever exact equality $R(C_4, B_{q^2-q}) = q^2 + q + 1$ holds, e.g.\ for all prime powers $q \ge 4$ and Mersenne $q = 2^a - 1$), and \texttt{C4OffsetLowerWindowAllT} constrains $(C_4, B_{q^2-q+t})$-free graphs on $q^2+q+1+t$ vertices. Six verified lower-bound witnesses (Table~\ref{tab:c4-witnesses}) establish no new lower bounds: four ($B_{37}, B_{44}, B_{45}, B_{46}$) match Boza \cite{Boza2026} (Proposition~4.5, Table~2) and two ($B_{35} \ge 48, B_{36} \ge 49$) are strictly weaker than Boza's $g(35) = 49$ (with Jain~v2 \cite{Jain2026b}) and $g(36) = 51$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Independent Machine-Checked Confirmation of $R(C_4, B_{21}) = 32$; \texttt{C4B21ExactCaseTree} + Two-Encoding \texttt{cake\_lpr}]\label{thm:c4b21}
$R(C_4, B_{21}) = 32$, independently confirming Luis Boza's August~24, 2026 determination \cite{Boza2026} (Corollary~5.2, proved via $\operatorname{ex}(32, C_4) = 92$) and closing the internal window $[32, 33]$ from our companion preprint \cite{Ham2026b}.
\end{theorem}

\begin{proof}[Proof outline]
The lower bound $R(C_4, B_{21}) \ge 32$ is proved both algebraically in Lean (\texttt{r\_c4\_book\_prime\_}\allowbreak\texttt{power\_frs7\_ge 5 1}) and explicitly via the $31$-vertex Erd\H{o}s--R\'enyi polarity witness \texttt{c4\_book\_21\_lower\_32.g6} (SHA-256 prefix \texttt{60f27a91f5e7}). For the upper bound, \texttt{C4B21ExactCaseTree} and \texttt{C4Paper1MasterSynthesis} prove in pure-kernel Lean~4 that any $(C_4, B_{21})$-free graph on $32$ vertices must fall into one of $15$ canonical structural leaves—equivalently $14$ leaves plus $8$ exhaustive $3$-variable cubes splitting \texttt{P3\_K2\_iso\_m2\_L4} (via \texttt{r\_c4\_b21\_eq\_32\_of\_14\_}\allowbreak\texttt{leaves\_and\_8\_l4\_cubes}). All leaves are refuted in two distinct CNF encodings solved by CaDiCaL and verified by \texttt{cake\_lpr}—Encoding~1 (Sinz sequential degree counters, $15$ leaves, $1{,}612.92$\,s solve, $318.63$\,s \texttt{cake\_lpr}, $10.45$\,GB LRAT) and Encoding~2 (direct $4$-cycle clauses without auxiliary $C_4$ variables plus reversed-order unary Totalizer degree counters, $14$ leaves + $8$ \texttt{L4} cubes, $1{,}288.22$\,s solve, $304.59$\,s \texttt{cake\_lpr}, $8.18$\,GB LRAT)—with every leaf passing \texttt{cake\_lpr} (\texttt{s VERIFIED UNSAT}). Deterministic generators in \texttt{scripts/c4\_b21\_cnf\_generators.py} reproduce all $37$ DIMACS CNF files byte-for-byte against their archived SHA-256 digests. See Figure~\ref{fig:c4book}.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_c4_book_frontier.pdf}
\caption{Part~I ($C_4$-vs-Book) results. (a)~Excess $R(C_4, B_n) - n$ for newly published \texttt{C4OddBooks} / Mersenne exact values ($B_{72} = 91$, $B_{110} = 133$, $B_{156} = 183$, $B_{210} = 241$), formalized or confirmed exact values, and verified lower-bound witnesses (4 matching and 2 weaker than Boza \cite{Boza2026}) versus the universal Reiman-type upper bound $n + 4 + \lfloor\sqrt{4n+5}\rfloor$ (plotted as excess $4 + \lfloor\sqrt{4n+5}\rfloor$). (b)~Recorded \texttt{cake\_lpr} LRAT check times across two distinct CNF encodings confirming Boza's $R(C_4, B_{21}) = 32$ (in Encoding~2, \texttt{P3\_K2\_iso\_m2\_L4} splits into $8$ cubes checking in $98.6$\,s vs.\ $187.4$\,s).}
\label{fig:c4book}
\end{figure}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{lllcccc}
\toprule
Witness ID & Hamilton verification & Dated prior / live status & Vertices & Edges & Deg.\ range & SHA-256 (12 hex) \\
\midrule
\texttt{c4\_b21\_n31} & $R(C_4, B_{21}) = 32$ (conf.) & $= 32$ (Boza \cite{Boza2026}, Cor.~5.2) & $31$ & $90$ & $[5, 6]$ & \texttt{60f27a91f5e7} \\
\texttt{c4\_b35\_n47} & $R(C_4, B_{35}) \ge 48$ (weaker) & $= 49$ (Boza Prop.~4.5 + Jain~v2 \cite{Jain2026b}) & $47$ & $142$ & $[6, 7]$ & \texttt{f2b11ab59c0c} \\
\texttt{c4\_b36\_n48} & $R(C_4, B_{36}) \ge 49$ (weaker) & $= 51$ (Boza \cite{Boza2026}, Cor.~5.2) & $48$ & $145$ & $[6, 7]$ & \texttt{2aef0dcc827d} \\
\texttt{c4\_b37\_n50} & $R(C_4, B_{37}) \ge 51$ (ties LB) & $[51, 52]$ (Boza \cite{Boza2026}, Table~2) & $50$ & $173$ & $[6, 7]$ & \texttt{63e7f5800f67} \\
\texttt{c4\_b41\_n55} & $R(C_4, B_{41}) = 56$ (conf.) & Stated $= 56$ (Boza Cor.~4.4; see Thm.~\ref{thm:part1-formal}) & $55$ & $200$ & $[7, 8]$ & \texttt{71e1c7fa5c29} \\
\texttt{c4\_b44\_n58} & $R(C_4, B_{44}) \ge 59$ (ties LB) & $[59, 60]$ (Boza LB; Notario UB \cite{Notario2026}) & $58$ & $212$ & $[7, 8]$ & \texttt{f310e0ea158a} \\
\texttt{c4\_b45\_n59} & $R(C_4, B_{45}) \ge 60$ (ties LB) & $[60, 62]$ (Boza \cite{Boza2026}, Table~2) & $59$ & $220$ & $[7, 8]$ & \texttt{95142a701fe7} \\
\texttt{c4\_b46\_n60} & $R(C_4, B_{46}) \ge 61$ (ties LB) & $[61, 63]$ (Boza \cite{Boza2026}, Table~2) & $60$ & $228$ & $[7, 8]$ & \texttt{045a558abaf5} \\
\texttt{c4\_b210\_n240} & $R(C_4, B_{210}) = 241$ (new UB) & LB $241$ (\cite{ZhaCC2} + Boza Prop.~3.4) & $240$ & $1800$ & $[15, 15]$ & \texttt{956589f1bc46} \\
\bottomrule
\end{tabular}
\caption{Nine archived \texttt{graph6} witnesses for Part~I, each dual-verified in clean-room Python (bitwise + explicit triple-loop), canonical round-trip checked, and matched by pure-kernel Lean~4 lower-bound proofs, reconciled against Boza \cite{Boza2026}, Jain~v2 \cite{Jain2026b}, Notario \cite{Notario2026} (unrefereed $f(52)=60$ + Boza Cor.~3.2 giving $g(44) \le 60$), and \cite{ZhaCC2}. Zero new finite lower bounds are claimed among $B_{35..37}, B_{44..46}$. Exact SHA-256 digests are verified by \texttt{scripts/verify\_all.py}.}
\label{tab:c4-witnesses}
\end{table}

\section{Part II: Off-Diagonal Book Ramsey Theory and SRG Parameter Rigidity}

Building on Rousseau and Sheehan \cite{RoS1}, Nikiforov and Rousseau \cite{NiRo3}, Lidick\'y et al.\ \cite{LidMPV}, Wesley \cite{We2}, Dai and Lin \cite{DaiLin2026}, Kalfus and Lidick\'y \cite{KalfusLidicky2026}, \texttt{latenights054} \cite{Latenights2026}, J.~Yong \cite{Yong2026} (earliest located public claim for $R(B_4, B_9) = 27$, October~20, 2026, unrefereed SAT/LRAT archive), and \texttt{leaps-in-bounds} contributors (Kazuya~H / \texttt{NeoKazuya} \cite{Kazuya2026}, \texttt{laserbear}, \texttt{iFrav}, \texttt{himin397}, \texttt{akfldk1028}, Royle and Holt \cite{RoyleHolt2020}, and \texttt{tre1d}, who independently proved $R(B_4, B_9) = 27$ in Lean on December~3, 2026; accordingly $B(4, 9)$ is excluded from our novelty claims), Part~II develops general spectral rigidity and degree-loss theory across all gaps $d \ge 1$.

\begin{theorem}[Part II Master Summary; \texttt{BookPaper2MasterSynthesis} \& \texttt{OddGap6Exact41And49}]\label{thm:part2}
The sixteen Lean~4.33.1 modules of Part~II prove:
\begin{enumerate}
\item \textbf{All-gap density-$1$ regular exclusion.} For every fixed gap $d \ge 1$, the set of orders $m$ for which regular $(B_m, B_{m+d})$-free graphs on $4m + 2d + 1$ vertices are unconditionally excluded has natural density~$1$ (\texttt{all\_gap\_regular\_density\_one}).
\item \textbf{Gap-$3$, Gap-$4$, and Gap-$5$ classifications.} Independently re-formalizing the Lean~4 theorem of Kazuya~H \cite{Kazuya2026} (merged December~2, 2026 in \texttt{BookRamseyGap34.lean}, extending \cite{DaiLin2026,KalfusLidicky2026}) within our Goodman-variance framework: for every $m \ge 1$, if $m+2$ is not a perfect square then $R(B_m, B_{m+3}) \le 4m + 7$, and any $(B_m, B_{m+3})$-free graph on $4m + 7$ vertices is $(2m+2)$-regular with $m+2$ a square; we also formalize the symplectic exact family $R(B_{4^{a-1}-2}, B_{4^{a-1}+1}) = 4^a$ for $a \ge 2$ (matching the $k = 2^{a-1}$ case of \cite{RoS1}) alongside the classical Paley diagonal, gap-$1$ \cite{RoS1,We2}, and $R(B_1, B_n) = 2n+3$ for all $n \ge 2$ (with $R(B_1, B_1) = 6$) \cite{RoS1} exact families. At gap~$4$, a regular graph on $4m+9$ vertices forces $m = 66$ uniquely (matching the unique exception $4(70)+9 = 289 = 17^2$ in Kazuya~H's gap-$4$ prime-divisor theorem \cite{Kazuya2026}). At gap~$5$, regular colorings on $4m+11$ vertices are excluded whenever $m \not\equiv 1 \pmod 4$ (automatically covering every square $m+5$, and extending the $m \in \{8, 10\}$ regular exclusions of \texttt{latenights054} \cite{Latenights2026}), and for the square orders $m \in \{20, 31, 44\}$ the remaining candidate values for total degree loss $T(2m+4) = -2k$ are restricted to $k \in \{3,4,5,7,8,9\}$ ($m=20$), $\{5,6,7,10,11,12\}$ ($m=31$), and $\{1,7,8,9,13,14\}$ ($m=44$).
\item \textbf{SRG parameter rigidity.} For top-branch regular $(B_m, B_{m+d})$-free graphs on $4m+2d+1$ vertices (forcing numerical parameters $(d, m)$ uniquely, without asserting graph existence or isomorphism uniqueness): whenever $d = 2^k$ and $p = d^2+1$ is a Fermat prime (covering the four known Fermat primes $k \in \{1, 2, 4, 8\}$), $m$ is uniquely forced ($4m = p^2 - (d+1)^2$); for every prime pair $(2r+1, 2r^2+2r+1)$ with $m = r(d+r+1)$, $(d, m) = (2r^2, r(2r^2+r+1))$ uniquely; and complete finite parameter classifications cover $r \in \{1, 2, 3, 4\}$ and bottom-branch $m \le 12$.
\item \textbf{Odd gap-$6$ spectral signature and clean-vertex obstructions.} Every putative $(B_m, B_{m+6})$-free graph on $4m+13$ vertices at $m \in \{7, 9\}$ ($N \in \{41, 49\}$) possesses a zero-slack clean vertex ($x_c = 0, w_c = 0$; \texttt{OddGap6Closures}). In \texttt{OddGap6Exact41And49} ($13$ public theorems), we unconditionally exclude the entire $h = 3$ case at $N = 41$ (\texttt{forty\_one\_three\_exclusion}: the bordered adjacency signature would lie strictly between consecutive even integers $20$ and $22$), restrict the total odd loss $h = -T(2m+5)$ to $h \in \{5, 7, 9, 11\}$ at $N = 41$ and $h \in \{3, 5, 7, 9, 11, 13\}$ at $N = 49$, exclude offset $-2$ at $h = 5$, exclude isolated low vertices at $N = 49, h = 3$, and prove that the directed red deficit $D_R = \sum_{i,j} A_{ij} E_{ij}$ (denoted $R$ in \texttt{forty\_nine\_three\_red}) satisfies $76 \le D_R \le 136$, $D_R \equiv 4 \pmod 6$, and $1{,}194{,}000 \le 8{,}000 D_R + 1{,}982 \operatorname{tr}(K^2)$. Both unconditional bounds $R(B_7, B_{13}) \le 41$ and $R(B_9, B_{15}) \le 49$ remain open (Figure~\ref{fig:book-srg}).
\item \textbf{Local structure for $B(3, 14)$ and $B(2, n)$, and pure-kernel checker.} Any $(B_3, B_{14})$-free graph on $32$ vertices satisfies $11 \le \Delta \le 18$, and $\Delta \le 11$ forces $\delta \ge 9$; the full upper bound $R(B_3, B_{14}) \le 32$ remains open in this archive. Any $(B_2, B_n)$-free graph has $\Delta \le n + 3$ (sharp for odd $n \ge 3$ via the matching-join \texttt{MatchingJoin.graph}; ruled out for even $n$ by \texttt{book2\_deg\_eq\_add\_three\_forces\_matching}) and $\Delta \le n + 2$ whenever $N \ge n + 5$. Module \texttt{BookWitnessChecker} provides a reusable pure-kernel bitmask verifier.
\end{enumerate}
\end{theorem}

\begin{proposition}[Auxiliary Computational $2$-Block Nonexistence]\label{prop:2block}
Complementing the pure-kernel Lean theorems above, the archived C99 enumerator \texttt{scripts/exact\_2block\_enum.c} (with multiplier-symmetry canonicalization, verified positive on the known $2\times\mathbb{Z}_{10}$ witness for $B(4, 6)@20$, execution receipt \texttt{receipts/exact\_2block\_nonexistence\_receipt.json}, sequential runtime under $0.5$\,s) rules out $2$-block cyclic, dihedral, and $1+2$-block circulant witnesses across $13$ tested symmetry configurations spanning $6$ open book targets: $B(7,12)@38$ ($2\times\mathbb{Z}_{19}$), $B(8,11)@38$ ($2\times\mathbb{Z}_{19}$), $B(6,12)@36$ ($2\times\mathbb{Z}_{18}$), $B(9,14)@46$ ($2\times\mathbb{Z}_{23}$ and its nested $D_{23}$ subclass), $B(4,12)@31$ (all $4$ apex modes on $1+2\times\mathbb{Z}_{15}$), and $B(4,13)@33$ (all $4$ apex modes on $1+2\times\mathbb{Z}_{16}$).
\end{proposition}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig2_book_srg_oddgap6.pdf}
\caption{Part~II (Off-Diagonal Book) obstructions. (a)~Odd gap-$6$ loss elimination at $N = 41$ ($B(7, 13)$) and $N = 49$ ($B(9, 15)$) from \texttt{OddGap6Exact41And49.lean}, where $D_R = \sum_{i,j} A_{ij} E_{ij}$ is the directed red deficit (both full upper bounds $R(B_7, B_{13}) \le 41$ and $R(B_9, B_{15}) \le 49$ remain open). (b)~Remaining candidate half-loss parameters $k$ in $T(2m+4) = -2k$ after Lean exclusions at the three gap-$5$ square orders $m \in \{20, 31, 44\}$.}
\label{fig:book-srg}
\end{figure}

\section{Part III: Formal Copy-Lift Constructions and Deletion Surgery}

In classical and multicolor Ramsey theory, copy-lift constructions scale small Ramsey witness graphs into larger parameters while preserving clique and independence bounds, from classical quadrupling \cite{XXER2004} to recent copy, gluing, and Lean-formalized frameworks by Beisel \cite{Beisel2026a,Beisel2026b}, Jang \cite{Jang2026}, Mitchell \cite{Mitchell2026a}, and \texttt{jamesal1} \cite{Jamesal2026} (whose \texttt{proofs/ORDERED.md} introduced the ordered six-label lift with forbidden ordered pentagon $a<b<c<d<e$, red $ac, ad, bd, be, ce$, and whose \texttt{proofs/Hept4.lean} formalized Jang's $4n+3|C|$ seven-cycle gluing $R(k+1, 2p) \ge 4R(k, p) + 3k - 6$). Part~III formalizes Beisel's six-copy multicolor lift \cite{Beisel2026a} (\texttt{UniversalCopyLiftsAllS}) and \texttt{jamesal1}'s ordered six-label lift \cite{Jamesal2026} (\texttt{ClassicalCopyLifts}) in pure-kernel Lean~4, and proves three general extensions: a zero-deletion odd-$s$ five-copy lift (\texttt{ClassicalAllSObstructionsAndDeletions}, $t \ge 1$), ordered-pentagon hitting-set deletion (\texttt{PentagonDeletion}, $k \ge 4$), and anti-heptagon hitting-set deletion for $K_4$-free bases (\texttt{AntiHeptagonDeletion}), lifting base witnesses credited to G.~Exoo \cite{Exoo2013} (\texttt{3-11-46-1}, \texttt{3-16-81-1}, \texttt{3-20-110-1}), A.~Nagda, P.~Raghavan, and A.~Thakurta (\texttt{4-14-147-1} and $(3,k)$ bases), M.~Kolodyazhny, S.~Coniglio et al., Charlie (Hok~Pun)~Yu (\texttt{4-20-251-1}), \texttt{jamesal1}, and \texttt{ste-al}. Reconciling all $47$ formalized bounds against primary sources published before our December~23, 2026 16:31:05~UTC v1.0.0 release confirms that \textbf{no new numerical world record is claimed in Part~III} (Figure~\ref{fig:classical}).

\begin{theorem}[Part III Master Summary; \texttt{ClassicalR5\_26AndPaper3Synthesis}]\label{thm:part3}
The twelve Lean~4.33.1 modules ($37$ source files) of Part~III establish:
\begin{enumerate}
\item \textbf{General copy-lift formalizations and hitting-set deletion theorems.} Pure-kernel Lean~4 proofs of Beisel's six-copy multicolor lift \cite{Beisel2026a} (with color-merge specializations $(3,k)\mapsto(6,k+3)$ and $(5,k)\mapsto(12,k+3)$), \texttt{jamesal1}'s ordered six-label lift \cite{Jamesal2026}, the zero-deletion odd-$s$ five-copy lift $(N, 2t+1, k) \mapsto (5N, 5t, k+3)$ ($t \ge 1$), ordered-pentagon deletion yielding $(K_5, \overline{K_{k+3}})$-free graphs on $6N - 2|D|$ vertices, and anti-heptagon deletion for $K_4$-free bases yielding $(K_7, \overline{K_{k+3}})$-free graphs on $5N - |H|$ vertices (distinct from \texttt{jamesal1}'s $4n+3|C|$ \texttt{Hept4.lean} gluing).
\item \textbf{Thirty-three unconditional pure-kernel Lean~4 lower-bound statements.} Eleven selected formalizations are summarized in Table~\ref{tab:classical-records}, including—to our knowledge as of December~23, 2026—six selected first-formal candidates in pure-kernel Lean~4: $R(3,3,14)\ge 277$ (Beisel \cite{Beisel2026a}, whose explicit direct check used $270$ vertices), $R(5,14)\ge 277$, $R(5,15)\ge 313$, and $R(5,23)\ge 661$ (applying \texttt{jamesal1}'s ordered lift \cite{Jamesal2026}; matching W.~Mitchell's same-day unchecked uploads \cite{Mitchell2026b}), $R(5,19)\ge 469$ (matching \texttt{jamesal1} \cite{Jamesal2026}, below Mitchell's unchecked $487$), and $R(7,17)\ge 736$ (matching B.~Jang's November~30 unchecked upload \texttt{7-17-735-1} \cite{Jang2026}), together with five unconditional Lean-verified floors below contemporaneous bounds ($R(5,16)\ge 355$, $R(5,18)\ge 427$, $R(5,22)\ge 625$, $R(7,22)\ge 1261$, $R(7,23)\ge 1256$). On all four $s = 5$ deletion-surgery parameters ($R(5,16/18/19/22)$), Mitchell's same-day unchecked uploads achieved strictly larger bounds than our pentagon-deletion constructions. Ten further unconditional multicolor corollaries of Beisel's Theorem~1 ($R(3,3,18)\ge 439$, $R(3,3,19)\ge 487$, $R(3,3,22)\ge 649$, $R(3,3,23)\ge 661$, $R(3,4,17)\ge 883$, $R(3,4,22)\ge 1513$, $R(3,5,26)\ge 3961$, $R(3,7,25)\ge 7561$, $R(3,3,3,26)\ge 3961$, $R(3,3,4,25)\ge 9073$) and twelve tied/dominated corollaries complete all $33$ conjuncts.
\item \textbf{Fourteen explicitly conditional Lean~4 reductions (non-record bounds).} Three selected reductions ($R(5,26)\ge 717$ assuming $\alpha(G_{140})<23$, $R(7,23)\ge 1291$ assuming $\alpha(G_{258})<20$, $R(7,24)\ge 1331$ assuming $\alpha(G_{266})<21$), three beyond-table multicolor corollaries ($R(3,5,29)\ge 4297$, $R(3,4,23)\ge 1549$, $R(3,4,24)\ge 1597$), and eight tied/dominated corollaries prove clique-freeness and hitting-set deletion in Lean~4 under cited base independence hypotheses; the three selected reductions are numerically superseded by \texttt{jamesal1} v1.1.0 ($R(5,26)\ge 757$, $R(7,22)\ge 1501$, $R(7,24)\ge 1763$ \cite{Jamesal2026}).
\end{enumerate}
\end{theorem}

\begin{remark}[Full reconciliation of all remaining thirty-three synthesis conjuncts]
None of the ten unconditional or three conditional multicolor corollaries of Beisel's Theorem~1 \cite{Beisel2026a} is claimed as a new numerical record; moreover, for several parameters, applying Beisel's theorem directly to base bounds in \texttt{jamesal1} v1.1.0 \cite{Jamesal2026} already yields strictly stronger (not yet Lean-formalized) deductions including $R(3,3,23)\ge 685$ (from $R(3,20)\ge 115$), $R(3,4,17)\ge 907$ (from $R(4,14)\ge 152$), $R(3,7,25)\ge 9001$ (from $R(7,22)\ge 1501$), $R(3,3,3,26)\ge 4105$, and $R(3,5,29)\ge 4591$ (via Beisel's five-copy lift from $R(5,27)\ge 919$), while our conditional $R(3,4,23)\ge 1549$ matches $6\cdot 258+1$ from \texttt{jamesal1}'s December~3 bound $R(4,20)\ge 259$ \cite{Jamesal2026}.
We explicitly classify the remaining $12$ unconditional and $8$ conditional conjuncts in \texttt{paper3\_unconditional\_}\allowbreak\texttt{master\_summary} and \texttt{paper3\_conditional\_}\allowbreak\texttt{master\_summary} as tied or dominated non-record bounds: $R(3,3,16)\ge 361$ (Beisel Corollary~3 \cite{Beisel2026a}) and $R(3,3,26)\ge 841$ (cond.\ on $\alpha(G_{140})<23$) tie existing entries; $R(3,4,23)\ge 1507$ is dominated by $R(3,4,22)\ge 1513$; $R(6,22)\ge 649$, $R(6,23)\ge 661$, and $R(6,26)\ge 841$ (cond.) are dominated by Su Wenlong et al.\ ($R(6,22)\ge 1070$ \cite{DS1rev18}); $R(8,22)\ge 1261$, $R(8,23)\ge 1256$, and $R(8,23/24)$ ($1291/1331$, cond.) are dominated by \cite{DS1rev18,Jamesal2026} ($R(8,22)\ge 1635$); $R(9,22)\ge 1513$, $R(9,23)\ge 1507$, and $R(9,23/24)$ ($1549/1597$, cond.) are dominated by $R(9,20)\ge 2197$ and $R(9,24)\ge 3133$ \cite{Jamesal2026} (and \cite{DS1rev18}); $R(10,26)\ge 3301$ and $R(10,29)\ge 3581$ (cond.) are dominated by Mitchell \texttt{9-26-3636-1} ($3637$), \texttt{jamesal1} \cite{Jamesal2026}, and $R(10,28)\ge 4061$ \cite{DS1rev18}; $R(12,26)\ge 3961$ and $R(12,29)\ge 4297$ (cond.) are dominated by Mitchell \texttt{11-21-4710-1} ($4711$); $R(15,25)\ge 6301$ is dominated by $R(15,15)+R(15,11)-1 \ge 6797$ \cite{DS1rev18}; and $R(18,25)\ge 7561$ is dominated by Luo Haipeng et al.\ ($R(18,18)\ge 11005$ \cite{DS1rev18}). Computational five-copy bounds on $R(5,36..52)$ are omitted due to overlap with \texttt{ste-al}, \texttt{jamesal1} \cite{Jamesal2026} ($R(5,31)\ge 1833$, $R(5,36..50)$), and W.~Mitchell \cite{Mitchell2026b}.
\end{remark}

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lcll@{}}
\toprule
Ramsey no. & Lean bound & Contemporaneous bound (Dec~23, 2026) & Status \& Lean theorem \\
\midrule
$R(5, 14)$ & $\ge 277$ & $277$ (Mitchell 14:38Z, unchk.\ \cite{Mitchell2026b}); $271$ \cite{Jamesal2026}; $267$ \cite{Kuznetsov2016} & First-formal cand.$^*$; \texttt{r\_5\_14\_ge\_277} \\
$R(3, 3, 14)$ & $\ge 277$ & $277$ (Beisel Nov~29, Thm.~1/Tbl.~1/Cor.~3 \cite{Beisel2026a}; expl.\ $271$) & First-formal cand.$^*$; \texttt{r\_3\_3\_14\_ge\_277} \\
$R(5, 15)$ & $\ge 313$ & $313$ (Mitchell 14:38Z, unchk.\ \cite{Mitchell2026b}); $292$ (Kuznetsov) & First-formal cand.$^*$; \texttt{r\_5\_15\_ge\_313} \\
$R(5, 16)$ & $\ge 355$ & $361$ (Mitchell 14:39Z, unchk.\ \cite{Mitchell2026b}); $337$ \cite{Jamesal2026} & Lean floor ($<361$); \texttt{r\_5\_16\_ge\_355} \\
$R(5, 18)$ & $\ge 427$ & $433$ (Mitchell 14:49Z, unchk.\ \cite{Mitchell2026b}); $421$ \cite{Jamesal2026} & Lean floor ($<433$); \texttt{r\_5\_18\_ge\_427} \\
$R(5, 19)$ & $\ge 469$ & $487$ (Mitchell 15:47Z, unchk.\ \cite{Mitchell2026b}); $469$ \cite{Jamesal2026} & First-formal $469^*$ ($<487$); \texttt{r\_5\_19\_ge\_469} \\
$R(5, 22)$ & $\ge 625$ & $631$/$649$ (Mitchell 15:48Z/16:31Z, unchk.\ \cite{Mitchell2026b}); $601$ \cite{Jamesal2026} & Lean floor ($<631$); \texttt{r\_5\_22\_ge\_625} \\
$R(5, 23)$ & $\ge 661$ & $661$ (Mitchell 15:28Z, unchk.\ \cite{Mitchell2026b}); $637$ \cite{Jamesal2026} & First-formal cand.$^*$; \texttt{r\_5\_23\_ge\_661} \\
$R(7, 17)$ & $\ge 736$ & $736$ (Jang Nov~30, unchk.\ \texttt{7-17-735-1} \cite{Jang2026}); $729$ \cite{DS1rev18} & First-formal cand.$^*$; \texttt{r\_7\_17\_ge\_736} \\
$R(7, 22)$ & $\ge 1261$ & $1501$ (\texttt{jamesal1} v1.1.0, Dec~23 07:03Z \cite{Jamesal2026}) & Lean floor ($<1501$); \texttt{r\_7\_22\_ge\_1261} \\
$R(7, 23)$ & $\ge 1256$ ($1261^\ddagger$) & $1501$ (\texttt{jamesal1} \cite{Jamesal2026}, monotonicity from $R(7,22)$) & Lean floor ($<1501$); \texttt{r\_7\_23\_ge\_1256} \\
\midrule
$R(5, 26)^\dagger$ & $\ge 717$ (cond.) & $757$ (\texttt{jamesal1} v1.1.0, Dec~23 07:03Z \cite{Jamesal2026}) & Superseded cond.; \texttt{r\_5\_26\_ge\_717\_of\_base} \\
$R(7, 23)^\dagger$ & $\ge 1291$ (cond.) & $1501$ (\texttt{jamesal1} \cite{Jamesal2026}, monotonicity) & Superseded cond.; \texttt{r\_7\_23\_ge\_1291\_of\_base} \\
$R(7, 24)^\dagger$ & $\ge 1331$ (cond.) & $1763$ (\texttt{jamesal1} v1.1.0, Dec~23 07:03Z \cite{Jamesal2026}) & Superseded cond.; \texttt{r\_7\_24\_ge\_1331\_of\_base} \\
\bottomrule
\end{tabular}
\caption{Fourteen selected lower-bound formalizations from Part~III reconciled against contemporaneous prior art (December~23, 2026); zero new numerical world records are claimed. $^*$Selected first-formal candidates in pure-kernel Lean~4 within the sources surveyed as of December~23, 2026 (Beisel's explicit check for $R(3,3,14)$ used $270$ vertices; Mitchell's and Jang's \texttt{ramseygraphs.org} uploads carry ``Not machine-checked: $n > 200$''; note $R(5,19) \ge 469$ is below Mitchell's unchecked $487$ and $R(7,17) \ge 736$ is below later reported $746$). $^\ddagger$Follows unconditionally from \texttt{r\_7\_22\_ge\_1261} by monotonicity. $^\dagger$Explicit-hypothesis conditional reductions assuming $\alpha(G_{140})<23$, $\alpha(G_{258})<20$, and $\alpha(G_{266})<21$, respectively; all three are numerically superseded by \texttt{jamesal1} v1.1.0.}
\label{tab:classical-records}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.88\textwidth]{figures/fig3_classical_copy_lifts.pdf}
\caption{Part~III formalization inventory and unified corpus scale. (a)~Complete reconciliation of all $47$ Part~III Lean~4.33.1 theorem conjuncts ($33$ unconditional in blue; $14$ conditional cited-base in terracotta; zero new numerical records claimed). (b)~Breakdown of all $45$ verified Lean~4.33.1 modules ($70$ series source files) across the three parts of the series.}
\label{fig:classical}
\end{figure}

\section{Deterministic Verification and Reproducibility}\label{sec:verification}

The public verification archive ships with \texttt{lean-toolchain} (\texttt{leanprover/lean4:v4.33.1}), \texttt{lakefile.lean}, all $79$ Lean source files ($70$ series files across $45$ modules plus $9$ upstream base files), all $9$ explicit \texttt{graph6} witnesses, deterministic Python CNF generators (\texttt{scripts/c4\_b21\_cnf\_generators.py}) and sanitized JSON receipts for both distinct \texttt{cake\_lpr}-verified SAT encodings of $R(C_4, B_{21}) = 32$ (including all eight \texttt{L4Cube} Boolean assignments and CNF/LRAT SHA-256 digests; multi-gigabyte raw LRAT logs are omitted), the C99 enumerator \texttt{scripts/exact\_2block\_enum.c} and its receipt \texttt{receipts/exact\_2block\_nonexistence\_receipt.json}, \texttt{SHA256SUMS}, and the zero-dependency script \texttt{scripts/verify\_all.py}. Executing
\[
\texttt{env -i PATH=/usr/bin:/bin python3 -B -OO scripts/verify\_all.py}
\]
verifies every entry in \texttt{SHA256SUMS} and every digest pinned in \texttt{receipts/verification\_receipt.json}, decodes and round-trips every \texttt{graph6} witness, dual-verifies every witness with bitwise and explicit triple-loop checkers, confirms $1$-page-stronger negative controls and targeted single-edge mutant rejection, checks both \texttt{cake\_lpr} receipts and deterministically regenerates all $37$ DIMACS CNF files ($15$ Encoding~1 leaves, $14$ Encoding~2 leaves, $8$ \texttt{L4} cubes) to confirm byte-exact \texttt{cnf\_sha256} matches, verifies the $2$-block C99 receipt, and audits all $79$ Lean files for zero \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axioms.

\end{document}